\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Capacity, arithmetic gaps and the matrix Lehmer constants}}
\title[Determinants and capacity]{Capacity, arithmetic gaps and the matrix Lehmer constants}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We prove equality of the two matrix Lehmer constants in L\"uck's Problem~3.3 for every nontrivial group with integer ranks and determinant bound one. A rectangular integral matrix of determinant $D^+$ with kernel omitted has at most $\lfloor (D^+)^2\rfloor$ active coordinates in its kernel and range together. This is sharp. For free affine pencils at bounded $D^+$ there are only finitely many active projection pairs up to permutations and relabelling, with no dimension or alphabet bound.

For free group matrices of bounded size, word length and alphabet, the determinant values form a locally finite set regardless of coefficient heights. A sharp two-sided capacity inequality gives a finite computable set of algebraic candidates. We identify the first determinant interval for pencils over a free product with a free abelian group.
\end{abstract}
\maketitle
For a rectangular integral matrix with $D^+<\sqrt2$, deletion of zero rows and columns leaves an injective square matrix, possibly empty. Indeed a nontrivial projection cannot have just one active coordinate when its trace is integral. The coordinate estimate of Theorem~\ref{p49:weak} therefore rules out any such coordinate. This reduction applies to every matrix below $\sqrt2$, including the entire interval $(1,2/\sqrt3)$ of Theorem~\ref{p48:lehmer}.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:51]{A sharp comparison with capacity} & \pageref{part:51}\\
II. & \hyperref[part:48]{The first interval and the classical Lehmer problem} & \pageref{part:48}\\
III. & \hyperref[part:49]{Rectangular matrices and the two matrix constants} & \pageref{part:49}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{A sharp comparison with capacity}{51}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p51:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p51:#1}, \hyperref[p51:proof:#1]{proof on p.~\pageref*{p51:proof:#1}}}
\newcommand{\opcap}{\operatorname{cap}}
\newcommand{\cT}{\mathcal T}
\section{A bounded range of determinants}\label{p51:sec1}
Let $F_d$ be the free group on $d$ letters, and use the group trace $\tau$. For a rectangular matrix $T$ over $\C F_d$ write $\nu_T$ for the spectral measure of $|T|$ using $\cT=\Tr\otimes\tau$ on the domain with ordinary matrix trace. Put
\[
      D^+(T)=\exp\int_{(0,\infty)}\log s\,d\nu_T(s),\qquad
      D(T)=\exp\int_{[0,\infty)}\log s\,d\nu_T(s).
\]
Thus $D^+(0)=1$ and $D(T)=0$ if the kernel has positive dimension.

\begin{maintheorem}\label{p51:height}
Fix $b,d,\ell$ and a positive rational number $H$. For all matrices over $\Z F_d$ with at most $b$ rows and columns and word length at most $\ell$, the values $D^+(T)\le H$ belong to a computable finite set of real algebraic numbers. The same conclusion holds for $D$.
\end{maintheorem}

\begin{maintheorem}\label{p51:unbounded}
For rectangular pencils of bounded size,
\[
               L=A_0+\sum_{i=1}^d A_i u_i,\qquad A_i\in M_{m,n}(\Z),
\]
where the $u_i$ are the free generators, a computable finite set contains all values of $D^+(L)\le H$ simultaneously for every $d$. The same holds for $D$. Up to relabelling generators and adjoining unused ones, only finitely many pairs of kernel and closed range projections occur for $D^+(L)\le H$.
\end{maintheorem}

In particular each class has a computable gap immediately above one. The question of a gap uniform in the size and word length is L\"uck's extension of Lehmer's problem \cite{b51-luck,b51-ba}. In Theorem~\ref{p51:unbounded} the number of terms can grow without bound. Already in order two, triangular shears of arbitrary coefficient height and support have determinant one, so finiteness has to concern the values.

For square pencils of order $m$ with complex coefficients put $u_0=1$ and define
\[
       \Phi_A(Y)=\sum_{i=0}^d A_i Y A_i^*,\qquad
       \opcap(A)=\inf_{Y>0}\frac{\det\Phi_A(Y)}{\det Y}.
\]
\begin{maintheorem}\label{p51:capacity}
For every complex pencil as above of order $m$, writing $q=d+1$, with $q\ge2$ one has
\[
 e^{-m}\opcap(A)\ \le\ (1-1/q)^{m(q-1)}\opcap(A)
                      \ \le\ D(L)^2\ \le\ \opcap(A).
\]
Both bounds for fixed $q$ are optimal. The factor $e^{-m}$ is optimal uniformly in $q$.
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\definecolor{branch}{RGB}{0,105,98}
\tikzset{dot/.style={circle,inner sep=1.85pt,fill=MidnightBlue}}
\foreach \x/\a/\sign in {0/X/-1,3.9/Y/1}{
 \node[draw=MidnightBlue,circle,fill=MidnightBlue!4,minimum size=.98cm] at (\x,0) {$\a_i$};
 \foreach \y in {-1,1}{
  \draw[branch,thick] (\x+.37*\sign,.24*\y)--(\x+1.25*\sign,\y) node[dot]{};
  \foreach \dy in {-.34,.34}{\draw[branch] (\x+1.25*\sign,\y)--(\x+1.87*\sign,\y+\dy);}
 }}
\draw[dashed,BrickRed,very thick] (.5,0)--(3.4,0) node[midway,above] {$A_i$};
\draw[BrickRed,thick] (1.81,-.16)--(2.09,.16);
\node[align=center] at (1.95,-1.64) {Delete one edge, then restore it.};
\draw[black!25] (6.25,-1.83)--(6.25,1.69);
\node[anchor=west] at (6.46,1.29) {$P_i=X^{1/2}A_i Y_i A_i^*X^{1/2}$};
\node[anchor=west,text=branch] at (6.46,.48) {$\displaystyle\sum P_i=I-tX$};
\node[anchor=west] at (6.46,-.45) {$X^{1/2}\Phi_A(Y)X^{1/2}$};
\node[anchor=west] at (6.46,-1.25) {$\displaystyle\hspace{10mm}=\sum P_i(I-P_i)$};
\end{tikzpicture}
\caption{The branch blocks $X_i,Y_i$ become $X,Y$ after the edge returns. Replacing $Y_i$ by $Y$ costs the factor $I-P_i$ in each summand. The same factors occur in the exact determinant. Cancelling them leaves a determinant ratio maximized by equal matrices.}\label{p51:fig}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Integral group matrices&Theorem~\go{height}, including kernels by the normalized leading coefficient.\\
Unbounded free rank&Theorem~\go{unbounded}. Theorem~\go{graphs} also determines the two projections for rational expressions.\\
Sharp comparison&Theorem~\go{capacity}, using Lemmas~\go{product} and \go{averaging}. Equality is Theorem~\go{equality}.\\
Taking orbit limits&Proposition~\go{orbits} and Lemma~\go{balance}.\\
\bottomrule
\end{tabularx}
\end{center}

Mai and Speicher \cite[Theorem 1.2]{b51-ms} express the determinant of a matrix semicircular element in terms of capacity. With the same trace normalization their squared determinant has the factor $e^{-m}$. Kargin \cite{b51-ka} treats shifted matrix semicircles. Here the lower endpoint is approached by pencils in increasingly many Haar unitaries. Ben Aribi \cite[Theorem 2.3]{b51-ba} computes the scalar equal-weight determinant used at that endpoint. We obtain it below from the same equations that give the matrix inequality.
\section{The determinant on the tree}\label{p51:sec2}

\begin{lemma}\label{p51:product}
For $t>0$ there are unique positive definite branch matrices satisfying
\[
 X_i^{-1}=tI+\sum_{j\ne i} A_jY_j A_j^*,\qquad
 Y_i^{-1}=tI+\sum_{j\ne i} A_j^* X_j A_j.
\]
Define $X,Y$ by the same formulas with all indices in both sums. Then the matrices $P_i=X^{1/2}A_iY_i A_i^* X^{1/2}$ satisfy
\begin{align}
 \sum P_i&=I-tX,\qquad
 X^{1/2}\Phi_A(Y)X^{1/2}=\sum P_i(I-P_i),\label{p51:flow}\\
 D(t^2 I+L^*L)&=\frac{\prod_i\det(I-P_i)}{\det X\det Y} .\label{p51:value}
\end{align}
\end{lemma}
\begin{proof}\pf{product}
The self-adjoint dilation with upper right block $L$ acts on a bipartite tree. The column vertex $g$ joins the row vertices $u_i g$. Contracting the colour zero edges gives the Cayley tree. Let $H$ be this dilation. The diagonal blocks of $(tI-iH)^{-1}$ at a row and a column are $X,Y$. Removing the edge of colour $i$ gives the two branch blocks in Figure~\ref{p51:fig}. Indeed all these blocks are positive definite by bipartiteness, and eliminating disjoint branches gives the equations by right translation. If two positive solutions are within a factor $c\ge1$ of one another in both Loewner orders, the term $tI$ makes all comparisons strict for $c>1$ after substitution and inversion. Taking the least such $c$ proves uniqueness.

The first identity is the defining equation for $X$. For the second, restoring the edge gives $Y=Y_i-Y_i A_i^*X A_iY_i$ by the inverse formula. Also
\[
                \det(I-P_i)=\det(I+X_i A_iY_iA_i^*)^{-1}.
\]
Differentiate the logarithm on the right of \eqref{p51:value}, writing the denominator as the two full inverse determinants in the numerator and using the last display. The contributions from $dY_i$ cancel, since the coefficient from $\log\det X^{-1}$ is $A_i^*X A_i$ in the trace pairing, the same as that from $\log\det(I+X_i A_iY_iA_i^*)$. The contributions from $dX_i$ cancel by symmetry. The explicit derivative is $\Tr X+\Tr Y$. This equals $2t\,\cT((t^2I+L^* L)^{-1})$ by the dilation and traciality, which is the logarithmic derivative on the left. At infinity both sides are asymptotic to $t^{2m}$. This proves \eqref{p51:value}.
\end{proof}

\begin{lemma}\label{p51:averaging}
For $q\ge2$, let $P_i\ge0$ be matrices of order $m$ with $\sum_i P_i\le I$ and $P_i<I$. Then
\[
 \mathcal R(P)=\frac{\det(I-\sum_i P_i^2)}{\prod_i\det(I-P_i)}
                     \le (1-1/q)^{-m(q-1)}.
\]
If $q>2$, every sequence approaching the upper bound satisfies $P_i\to I/q$ for each $i$.
\end{lemma}
\begin{proof}\pf{averaging}
Consider two entries $P_1=B+D$, $P_2=B-D$ after renumbering. Replace $D$ by $\theta D$, $0\le\theta\le1$, leaving all other entries fixed. Write
\[
            Y=I-B,\qquad M=I-2B^2-\sum_{j>2}P_j^2.
\]
These matrices are positive definite. Indeed $\sum P_i^2\le (\max_i\|P_i\|)\sum P_i<I$. The comparison that permits noncommuting entries is
\begin{equation}\label{p51:square}
                2Y^2-M=(I-2B)^2+\sum_{j>2}P_j^2\ge0 .
\end{equation}
Relative to $\theta=0$, the numerator of $\mathcal R$ is multiplied by $\det(I-\theta^2 K)$ and the denominator by $\det(I-\theta^2 J^2)$, where
\[
              K=2D M^{-1}D,\qquad J=Y^{-1/2}D Y^{-1/2}.
\]
Both $K,J^2$ have spectrum in $[0,1)$. For every positive integer $a$,
\[
   \Tr K^a\ge\Tr (D Y^{-2}D)^a
                     \ge\sum_j|\lambda_j(Y^{-1}D)|^{2a}
                     =\Tr J^{2a}.
\]
The first inequality follows by inverting \eqref{p51:square} and ordering eigenvalues. For the second, triangularize $Y^{-1}D$ unitarily and apply scalar convexity to the diagonal of its squared modulus, whose entries dominate the squared diagonal entries of the triangular matrix. Thus every coefficient of $\theta^{2a}$ in the change of $\log\mathcal R$ is nonpositive. Partial averaging can only increase the ratio. If $I-2B$ is invertible and $D\ne0$, the first trace comparison is strict already at $a=1$.

Iterate pairwise averaging to reach the common value $S/q$, $S=\sum P_i$. For example replace $D$ by $D/2$ once for each pair in a fixed cycle and repeat. Each cycle strictly contracts the sum of squared deviations on the zero-sum space, by compactness of its unit sphere and the equality case of a single step. In an eigenvalue $s$ of $S$, the final ratio is
\[
                       (1-s^2/q)(1-s/q)^{-q}.
\]
This increases strictly up to $s=1$ by differentiation. The estimate follows.

For the limiting assertion take a convergent subsequence in the closed matrix interval. Its sum must be $I$. If the limit is nonconstant, apply a fixed finite number of the cycles just described to bring it arbitrarily close to the constant tuple. It is still nonconstant since the partial averages are invertible linear maps on tuples. For $q>2$ all entries are now strictly below $I$ and $I-2B$ is invertible for each pair. The transformed limit therefore has strictly smaller ratio than the upper bound by one more averaging step on an unequal pair. Continuity at the transformed limit and monotonicity contradict the assumed convergence. This argument allows the original limit to have an eigenvalue one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p51:capacity}]\pf{capacity}
For $Y>0$, the conditional expectation of $LYL^*$ onto the scalar matrix algebra is $\Phi_A(Y)$. Operator concavity of the logarithm, applied after adding a positive multiple of the identity and then taking its limit, gives
\[
                   D(L)^2\det Y\le\det\Phi_A(Y)
\]
by multiplicativity \cite{b51-fk}. This proves the upper bound.

For the lower bound take the particular $Y$ of Lemma~\ref{p51:product}. In the positive semidefinite order,
\[
          X^{1/2}\Phi_A(Y)X^{1/2}\ \le\ I-\sum_i P_i^2.
\]
By \eqref{p51:value} and Lemma~\ref{p51:averaging},
\[
 \opcap(A)\le\frac{\det\Phi_A(Y)}{\det Y}
        \le D(t^2 I+L^*L)\mathcal R(P)
        \le D(t^2 I+L^*L)(1-1/q)^{-m(q-1)}.
\]
Let $t$ decrease to zero.

A single invertible coefficient attains the upper bound. To see the optimal lower constant take $A_i=q^{-1/2} I$ for every $i$ and $q\ge2$. Then $\opcap(A)=1$ and all branch matrices are $xI$ with $x^{-1}=t+(1-1/q)x$. As $t\downarrow0$ the full blocks tend to $\sqrt{1-1/q}\,I$ and the $P_i$ to $I/q$. Hence $D(L)^2=(1-1/q)^{m(q-1)}\to e^{-m}$.
\end{proof}

\section{When two tuples give the same determinant}\label{p51:sec3}

Let $G=\mathrm{SL}_m(\C)\times\mathrm{SL}_m(\C)$ act by $(S,R)A=(S A_i R^{-1})_i$. Write $\|A\|_2^2=\sum_i\Tr A_i^* A_i$. For $1\le h\le m^5$ take the coefficients in independent commuting entries of $h$ by $h$ matrices $Z_i$ of
\begin{equation}\label{p51:invariants}
                     \det\left(\sum_i A_i\otimes Z_i\right).
\end{equation}
Denote the resulting finite list by $J(A)$. Its entries are integer polynomials in $A$, homogeneous of degree $mh$ in the respective list. By Derksen and Makam \cite[Theorems 1.4 and 1.11]{b51-dm} they generate the invariant ring in characteristic zero. Indeed generators of degree at most $m^6$ suffice, so the homogeneous description by determinants uses only $h\le m^5$ in these degrees. Trivial size one is immediate. Thus two lists coincide precisely when the orbit closures meet \cite[Theorem 1.1]{b51-sep}. Complex group orbits are constructible, so the Euclidean and algebraic closures agree.

\begin{proposition}\label{p51:orbits}
The function $D(L)$ is effectively semialgebraic over the real algebraic numbers and continuous in $A$. It is constant on the fibres of $J$.
\end{proposition}
\begin{proof}\pf{orbits}
The positive equations and limit in Lemma~\ref{p51:product} are expressible in the first-order theory of the reals. For continuity at a zero use upper semicontinuity, since $D(L)^2$ is a decreasing limit of continuous functions. At a positive value Theorem~\ref{p51:capacity} gives $\opcap(A)>0$. Thus there is no subspace $V$ with $\dim\sum_i A_i V<\dim V$. Indeed evaluating at $Y$ equal to $s I$ on $V$ and $I$ on its orthogonal complement makes the ratio tend to zero as $s\to\infty$ in that case.

Absence of such a subspace persists in a compact neighbourhood, by compactness of the Grassmannians. It implies positive capacity there. For clarity, in every pair of orthonormal bases the union of the entry supports of the $A_i$ has a perfect matching by Hall's theorem on coordinate subspaces. The largest product along a matching of the largest absolute entries at its positions is bounded below on the compact set of pairs of bases. This lower bound is unchanged by determinant-one diagonal scalings, so singular value decomposition bounds $\inf_{G}\|S A R^{-1}\|_2$ away from zero. For fixed $Y=R^{-1}R^{-*}$ of determinant one, minimizing the squared norm over $S$ gives $m\det(\Phi_A(Y))^{1/m}$ by arithmetic and geometric means and scaling. Thus
\begin{equation}\label{p51:inf}
                    \inf_G \|S A R^{-1}\|_2^2=m\opcap(A)^{1/m}.
\end{equation}
The range of all the coefficients spans the target here, so the matrix being scaled is positive definite.

Throughout the compact neighbourhood $D(L)>0$ by Theorem~\ref{p51:capacity}. The continuous semialgebraic functions
\[
               t\Tr Y=\cT\big(t^2(t^2 I+L^*L)^{-1}\big)
\]
decrease to zero uniformly by compactness as $t\downarrow0$. Use a closed ball for the neighbourhood. Their maximum is semialgebraic, so it is $O(t^\gamma)$ for some $\gamma>0$ by one-variable growth. Integrating twice this bound against $dt/t$ proves uniform convergence of the regularized logarithms. This proves continuity. Multiplicativity makes $D$ invariant under $G$. Continuity now gives the assertion on orbit closures.
\end{proof}

\begin{lemma}\label{p51:balance}
Every tuple with $0<D(L)\le H$ has in its orbit closure a tuple $B$ with the same determinant and invariants and
\[
                         \|B\|_2^2\le m e\, H^{2/m}.
\]
\end{lemma}
\begin{proof}\pf{balance}
Take a converging subsequence of a minimizing sequence in \eqref{p51:inf}. Theorem~\ref{p51:capacity} and Proposition~\ref{p51:orbits} give the result.
\end{proof}

\begin{maintheorem}\label{p51:equality}
Let $\opcap(A)>0$. Equality in the upper bound $D(L)^2\le\opcap(A)$ holds precisely when the orbit closure contains a tuple of a common positive multiple of partial isometries whose initial projections partition $I$ and whose final projections partition $I$. Zero blocks are permitted. For $q>2$ equality in the sharp lower bound holds precisely when the orbit closure contains a common positive multiple of a tuple of unitaries.
\end{maintheorem}
\begin{proof}\pf{equality}
At the minimizing tuple $B$ in Lemma~\ref{p51:balance}, differentiate the squared norm by left and right multiplication by exponentials of traceless Hermitian matrices. This gives
\[
             \sum B_i B_i^*=\sum B_i^*B_i=\alpha I,
             \qquad \alpha=\opcap(A)^{1/m}.
\]
If the upper bound is attained, the spectral law of $L_B L_B^*$ for normalized trace has arithmetic and geometric mean $\alpha$, hence $L_B L_B^*=\alpha I$ by strict concavity and faithfulness. In a finite algebra also $L_B^* L_B=\alpha I$. Distinct off-diagonal products of the free letters in each expansion are distinct group elements. Hence $B_i B_j^*=B_i^*B_j=0$ for $i\ne j$. Together these identities give the asserted partial isometries on dividing by $\sqrt{\alpha}$. Conversely such a tuple attains the upper bound, and the capacity at a limit point of the orbit is at least the original capacity, being an infimum of continuous functions constant in value on the orbit. Apply Proposition~\ref{p51:orbits} and the upper bound at $A$.

For equality in the lower bound, Lemma~\ref{p51:averaging} and the comparison in Theorem~\ref{p51:capacity} force $P_i\to I/q$. The tuple $Z_i=X^{1/2}A_iY^{1/2}$ satisfies $Z_i Z_i^*=P_i(I-P_i)$ by the branch calculation. Moreover $\det X\det Y$ tends to a positive finite number by \eqref{p51:value}. The tuple
\[
                   (\det X\det Y)^{-1/(2m)} Z_i
\]
belongs to the orbit, by making each scaling separately of determinant one. A subsequential limit is a common positive multiple of unitaries.

Conversely suppose such a tuple $B_i=cV_i$ is in the closure. For this tuple the branch equations are scalar as in the proof of Theorem~\ref{p51:capacity}, and its capacity is $(qc^2)^m$. Since $|\det A_i|=c^m$ for every $i$, the determinant inequality
\[
          \det\Phi_A(Y)^{1/m}\ge \sum_i\det(A_i Y A_i^*)^{1/m}
                                  =q c^2\det(Y)^{1/m}
\]
gives $\opcap(A)\ge\opcap(B)$. Here concavity and homogeneity of the determinant root follow, for example, from its expression as an infimum of normalized traces after determinant-one congruence. The opposite inequality follows by upper semicontinuity. The determinants agree by Proposition~\ref{p51:orbits}, proving equality.
\end{proof}
\section{Finiteness with no coefficient bound}\label{p51:sec4}

\begin{lemma}\label{p51:enumerate}
For full square pencils of prescribed order with $D(L)\le H$ and integral invariant list $J$, there is a computable bound, independent of $d$, on the absolute values of the entries of $J$ and on the number of indices occurring in its nonzero monomials. The determinants belong to a computable finite set of algebraic numbers.
\end{lemma}
\begin{proof}\pf{enumerate}
Allow any tuple admitting a bounded representative $B$ as in Lemma~\ref{p51:balance} with integral $J(B)$. Choose an integer $M>1$ with $M^2>3m\max(1,H)^2$. Put $p=m^6$. To count the terms in a fixed coefficient in \eqref{p51:invariants} of degree $mh$, allow both the determinant permutation and the assignments of the specified $Z$ entries to the factors. This gives the bound
\[
                        K=(p!)^2 M^p .
\]
Each coefficient is a sum of at most $(p!)^2$ products of at most $p$ entries bounded by $M$. If the monomial uses index $i$, each product has one coefficient from $B_i$. Hence when $\|B_i\|_{\rm HS}<1/K$ the coefficient has modulus less than one and vanishes by integrality.

Set all these small matrices to zero. This leaves $J$ unchanged since every monomial containing a deleted index already has zero coefficient. The determinant is unchanged by Proposition~\ref{p51:orbits}. At most $M^2K^2$ matrices remain by the squared norm bound. Keep the constant slot and relabel the remaining generators, which preserves all traces of words. Deletion, padding with zeros and relabelling preserve integrality of the invariant list.

For this bounded number of slots enumerate the integer lists in the box $[-K,K]$. For each list the condition that a complex tuple has this list and a given nonnegative determinant is a real formula over the rationals by Proposition~\ref{p51:orbits}. Its projection to the determinant coordinate is empty or a singleton. Real quantifier elimination computes these algebraic values. Including zero proves the theorem. The list is a finite superset, since integral values of the invariants alone need not certify an integral representative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p51:height}]\pf{height}
Let $T$ have $b'$ columns and let $k$ be the dimension of its kernel. It is an integer. For polynomial matrices the free-field theorem for free Haar generators \cite[Theorem 1.1]{b51-msy} gives this assertion. An occurrence $Uu_i^{-1}V$ is removed by adjoining a corner $u_i$ and off-diagonal entries $U,-V$. The Schur complement is the given term and the added corner adds one to rank. Applying this operation repeatedly proves integrality for group matrices too.

With central parameter $s$ linearize the full square matrix $sI+T^*T$ to an affine pencil $L_s$ of order $m$. Remove inverse letters as above and split a remaining product $UV$ by the same operation with corner $1$. Keep scalar coefficients on one side of the split. The coefficients $A_i(s)$ lie in $M_m(\Z[s])$. A bound on $m$ is computable from the input bounds, by using all words of length at most $2\ell$ in every entry whether they occur or not. Each inverse removal deletes one inverse letter, and each product split reduces the sum of excess lengths. For real $s>0$,
\[
                      D(L_s)=D(sI+T^*T).
\]
Indeed the corners have determinant one, and so do the triangular shears in Schur elimination, by multiplicativity and similarity to shears tending in norm to the identity.

Consider the scaled tuple $C_i(s)=s^{-k/m}A_i(s)$. Its determinant satisfies
\[
          D(L_{C(s)})=s^{-k}D(sI+T^*T)\longrightarrow D^+(T)^2 .
\]
Here $L_B$ denotes the pencil with tuple $B$. The limit follows by integrating $\log(s+x^2)$ on positive singular values and cancelling the kernel contribution. It is positive. Indeed the left side is positive semialgebraic for $s>0$, and the logarithmic derivative multiplied by $s$ is
\[
               -k+\cT\big(s(sI+T^*T)^{-1}\big)\longrightarrow0.
\]
A positive one-variable semialgebraic function has a leading power at zero. The derivative limit forces the exponent to be zero, as is also seen by integrating the logarithmic derivative.

Assume $D^+(T)\le H$. For all sufficiently small $s$, Lemma~\ref{p51:balance} applied with $H^2+1$ gives representatives $B(s)$ in a fixed bounded ball, with the same determinant and invariants as $C(s)$. Extract a limit $B$ along a sequence $s\downarrow0$. By Proposition~\ref{p51:orbits},
\[
                        D(L_B)=D^+(T)^2 .
\]
The key point is that the invariant list of $B$ is integral even though the scaled tuples need not be integral. Each invariant $f$ of degree $mh$ in the list satisfies
\[
                        f(B(s))=s^{-kh}f(A(s)),\qquad f(A(s))\in\Z[s].
\]
Boundedness forces every negative power to vanish. The limit is the integer coefficient of $s^{kh}$. The finite enumeration in Lemma~\ref{p51:enumerate} now applies with bound $H^2+1$. Taking positive square roots and ranging over the permitted sizes proves the result.
\end{proof}

\section{The kernel and range with arbitrarily many generators}\label{p51:sec5}

For the proof it is useful to allow a Schur complement
\[
                   T=E-CK^{-1}B,\qquad
                   \mathcal A=\begin{pmatrix}K&B\\ C&E\end{pmatrix}
\]
of an integral affine pencil in the letters $u_1,\ldots,u_d$. Assume that $K$ is square and $0<D(K)\le J_0$. It may be empty, when its determinant is one. Take the inverse in the algebra of affiliated operators. Fix a positive rational $J_0$ and an upper bound on the two dimensions of $\mathcal A$.

\begin{maintheorem}\label{p51:graphs}
For $D^+(T)\le H$ there are only finitely many triples
\[
                \left(D^+(T),\ \operatorname{proj}\ker T,\
                   \operatorname{proj}\overline{\operatorname{ran}T}\right)
\]
up to relabelling free generators and adjoining unused generators. The determinant belongs to a computable finite set of real algebraic numbers. This holds for every $d$, even for unbounded $T$.
\end{maintheorem}

We first explain how to record the two projections. Use the free field of the generators inside the affiliated operators \cite[Theorem 1.1]{b51-msy}. This identification follows by elimination, since full polynomial matrices of every order are invertible there. In particular, the free-field rank equals the trace of the range projection. One can see this by elimination to a rectangular identity block. The image over the affiliated ring is the module cut out by the range projection, by polar decomposition and inversion on the support. Isomorphic such modules have equal trace dimension, by the polar decomposition of an isomorphism.

We also use the algebra of operators with integrable $\log^+$ of the modulus, and multiplicativity of the determinant on it \cite[Propositions 2.5 and 2.6]{b51-hs}. The inverse of an injective bounded square matrix with positive determinant belongs to this algebra by spectral calculus. A block shear with entries in the algebra has determinant one. Its inverse is conjugate to it, and it is conjugate to its square. The first fact gives positivity by multiplicativity, and the second gives the value. All these statements use the ordinary matrix trace, by taking the corresponding power of the normalized determinant.

Let $r>0$ be the rank of $T$, the zero case being immediate. Choose a full $r$ by $r$ submatrix $P$ and move it to the upper left. Over the free field write
\begin{equation}\label{p51:factor}
        T=\binom{I}{Y}P\begin{pmatrix}I&X\end{pmatrix},\qquad
          X=P^{-1}T_{12},\qquad Y=T_{21}P^{-1}.
\end{equation}
Let $W$ be the square submatrix of $\mathcal A$ consisting of the auxiliary rows and columns and the rows and columns selected for $P$. Then $D(W)=D(K)D(P)>0$. Indeed $W$ is full by elimination, so its determinant is positive by Theorem~\ref{p51:capacity} and the matching argument in Proposition~\ref{p51:orbits}. Schur elimination gives the equality. Thus $X,Y$ belong to the logarithmically integrable algebra just described.

The kernel is the graph of $-X$ on the last coordinates and the closed range is the graph of $Y$ on the first ones. Equivalently use the kernel and range modules in \eqref{p51:factor}. The graphs have the stated projections since, for example, $\binom{I}{Y}(I+Y^*Y)^{-1/2}$ is an isometry onto the graph. Applying this polar decomposition on both sides gives
\begin{equation}\label{p51:angles}
  D^+(T)=D(P)D(I+Y^*Y)^{1/2}D(I+XX^*)^{1/2}.
\end{equation}
Indeed between the two isometries the middle product is square and injective, and the exterior isometries preserve its nonzero singular distribution. Both positive square roots have integrable $\log^+$ by functional calculus. In particular $D(W)\le J_0H$.

\begin{proof}[Proof of Theorem~\ref{p51:graphs}]\pf{graphs}
For each extra column $c$ of $\mathcal A$ restricted to the rows of $W$ and each coordinate vector $e$ of a selected nonauxiliary column, adjoin one row and column to form the pencil on the left below. Use the one on the right for each extra row $b$ restricted to the columns of $W$ and each selected nonauxiliary row vector $f^*$.
\[
                 \begin{pmatrix}W&c\\we^*&1\end{pmatrix},
       \qquad    \begin{pmatrix}W&fw\\b&1\end{pmatrix}.
\]
Here $w$ is one new free generator. The first pencil after elimination of the lower corner and of $K$ has determinant $D(K)$ times that of $P-T_{12,j}w e_0^*$, with $e_0$ the selected coordinate of $P$ and $j$ the extra column. This last matrix is a compression of $T$ with one coordinate inclusion changed by the extra entry $-w$. The inclusion has norm $\sqrt2$. The second pencil gives the corresponding change on rows. Hence every recorded pencil has determinant at most $2^{r/2}J_0 H$. Indeed the decreasing singular numbers of a compression are bounded by the original singular numbers times the norms of the two maps. This follows by restricting the input to the inverse image of the spectral subspace below a threshold, whose codimension can only decrease. Integrate the logarithm over the first $r$ units of dimension. Both pencils are full since the formal substitution $w=0$ gives an invertible matrix over the free field of the original variables.

Record the invariant lists of $K,W$ and these augmented pencils. The proof of Lemma~\ref{p51:enumerate} bounds the number of generator indices occurring in the lists and the absolute values of the integer entries. The union still has bounded size. We claim that the joint lists determine $D(P),X,Y$.

For $D(P)$ this follows from Proposition~\ref{p51:orbits}. For $X,Y$ use the fact that the lists determine every ordinary determinant on matrix inputs of every size. Indeed its coefficients are invariant polynomials, taking the constant slot to be the identity after evaluation. Whenever $W(Z)$ is invertible, divide the first augmented determinant by $\det W(Z)$, put $w=tV$ with arbitrary matrix $V$, and differentiate at zero. The answer is
\[
            -\Tr\big(V(e^* W^{-1}c)(Z)\big)=-\Tr(V X_{ij}(Z)).
\]
The second determinant gives $-\Tr(V Y_{ji}(Z))$. The trace pairing is nondegenerate. Thus equal lists give equal rational functions. To see separation directly, any nonzero difference of entries can be written as a Schur complement of a block diagonal denominator made of the two copies of $W$. The enlarged matrix is full, as are both denominators. All three admit invertible matrix evaluations at one common size, by the determinant criterion for full pencils \cite[Theorem 1.4]{b51-ggow} (homogenize, choose the extra input invertible and divide on the right), direct sums and intersecting nonempty open sets. This contradicts equality of the derivatives. The argument works over the union of the alphabets by padding with zeros.

Delete every unused generator index from the coefficients, keeping the constant slot and $w$. This preserves all lists since each coefficient of a monomial in the test matrices only uses the slots in that monomial. We only need $K,W$ and the indicated added rows and columns after deletion. In particular we need no assertion about the rank of the unused lower right block. The lists now range over finitely many possibilities, proving finiteness by \eqref{p51:factor} and \eqref{p51:angles}.

For effectivity enumerate the bounded lists and choose a simultaneous algebraic representative of each realizable collection of these pencils by real quantifier elimination, requiring positive determinants of $K,W$. Use the same shared blocks, coordinate entries and $w$ as above. Integral representatives are unnecessary. The entries of $X,Y$ are recovered as the indicated compressions of $W^{-1}c,bW^{-1}$. Each determinant in \eqref{p51:angles} is computable at these data. Indeed linearize sums and products by adjoining identity corners, and occurrences of $W^{-1},W^{-*}$ by adjoining $W,W^*$ as corners. This expresses the determinant as the determinant of a group matrix divided by powers of $D(W)$, using the shear identity above. Removing inverse letters as in the proof of Theorem~\ref{p51:height} leaves an affine pencil, to which Proposition~\ref{p51:orbits} applies. The ratio $D(W)/D(K)$ is computed in the same way. Including the zero rank case proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p51:unbounded}]\pf{unbounded}
Take the auxiliary corner empty in Theorem~\ref{p51:graphs}. For the determinant including the kernel add zero to the list.
\end{proof}

Theorem~\ref{p51:graphs} also gives finiteness of the two projections in Theorem~\ref{p51:height}. The linearization of $T$ itself there has a bounded auxiliary order and determinant one on the auxiliary corner, by the successive eliminations. In Theorem~\ref{p51:unbounded} the bound on omitted indices concerns the projections and the determinant. The original operator can still involve arbitrarily many letters.

\begin{research}\label{question-1}
For every $m,\ell$ and $H$, do the values $D^+(T)\le H$ form a finite set over all integral matrices with at most $m$ rows and columns and word length at most $\ell$, allowing arbitrarily many free generators? Theorem~\ref{p51:unbounded} handles all rectangular pencils without inverse letters. Linearizing all words introduces an order that can grow with the alphabet.
\end{research}
\par\endgroup

\begingroup
\piece{II}{The first interval and the classical Lehmer problem}{48}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p48:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p48:#1}, \hyperref[p48:proof:#1]{proof on p.~\pageref*{p48:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\HH}{\mathcal H}
\newcommand{\U}{\mathbb T}
\newcommand{\mz}{\mathfrak m}
\newcommand{\rr}{2/\sqrt{3}}
\newcommand{\sg}{\sigma}
\section{The interval below the three-term determinant}\label{p48:sec1}
Use ordinary matrix trace. Write $\D(T)=\exp((\Tr\otimes\tau)\log|T|)$, with value zero when the integral is $-\infty$. For a nonzero Laurent polynomial $P$ write $M(P)=\exp\int_{\U^a}\log|P|$ with Haar probability. Put $c=2/\sqrt3$.

\begin{maintheorem}\label{p48:lehmer}
Let $L=A_0+\sum_{i=1}^d A_i u_i$ be square with integer coefficients and $u_i$ free generators. The order and $d$ are arbitrary.
\begin{enumerate}
\item If all but at most one of $A_0,\ldots,A_d$ have rank at most one, then $\D(L)\in\{0,1\}\cup[c,\infty)$. The endpoint $c$ occurs.
\item If all but at most two have rank at most one, the set of values in $(0,c)$, over these pencils, equals the set of one-variable integer Mahler measures in $(0,c)$.
\end{enumerate}
\end{maintheorem}

The constant coefficient has the same standing as a variable coefficient. Multiplying on the left by $u_j^{-1}$ makes $A_j$ constant and replaces the other letters by a free basis. One arbitrary coefficient after this change allows a general constant matrix. Two allow also an arbitrary matrix multiplying a single generator.

Let $R=\Z[\Z^a]$, $a\ge0$, and take the group $\Z^a*F_d$, with free letters $u_1,\ldots,u_d$ from the second factor. We use square matrices of the form
\begin{equation}\label{p48:ring}
       T=A+\sum_{i=1}^d b_i u_i c_i ,
       \qquad A\in M_m(R),\quad b_i\in R^{m\times1},\quad c_i\in R^{1\times m}.
\end{equation}
Let $P_S$ be the coefficient of $\prod_{i\in S}x_i$ in the ordinary multiaffine determinant $\det(A+\sum b_i x_i c_i)$ over $R$.
\begin{maintheorem}\label{p48:torus}
The determinant $\D(T)$ is positive precisely when some $P_S$ is nonzero. In that case $\D(T)\ge M(P_S)$ for each nonzero $P_S$. If $\D(T)<c$, all these polynomials agree up to signed Laurent monomials and
\[
                              \D(T)=M(P_S).
\]
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\tikzset{p/.style={circle,draw=MidnightBlue,fill=MidnightBlue!5,minimum size=6mm},e/.style={->,draw=MidnightBlue}}
\node[p] (a) at (0,0) {$1$}; \node[p] (b) at (1.65,0) {$2$};
\draw[e] (a) to[bend left=25] (b); \draw[e] (b) to[bend left=25] (a);
\draw[e] (a) to[loop left] (a);
\node[p] (d) at (4,0) {$1$}; \node[p] (e) at (5.4,0) {$2$}; \node[p] (f) at (6.8,0) {$3$};
\foreach \x/\y in {d/e,e/d,e/f,f/e}{\draw[e] (\x) to[bend left=27] (\y);}
\draw[black!35] (7.8,-.97)--(7.8,.97);
\node[p] (v) at (9,0) {}; \node[p](w) at (11,0) {};
\draw[e] (v) to[bend left=35] node[above] {$P/Q$} (w);
\draw[e] (w) to[bend left=35] (v);
\node at (.6,-1.1) {Two vertices}; \node at (5.4,-1.1) {Two return paths};
\node at (10,-1.1) {One cycle};
\end{tikzpicture}
\caption{The rows of the reduced matrix point to its columns. In a component with branching, deletion and contraction give one of the two tests on the left, possibly with extra edges. Each costs at least $\log(4/3)$ in the logarithm of the squared determinant. On a single cycle the obstruction is a ratio of two Laurent minors.}\label{p48:fig}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question}&\textbf{Result and proof}\\\midrule
Which small values occur?&Theorems~\go{lehmer} and \go{torus}.\\
How does branching enter?&Lemma~\go{branch} gives the two finite tests in Figure~\ref{p48:fig}.\\
What can happen on a cycle?&Theorem~\go{pair} separates Laurent polynomials by weighted squared modulus.\\
Why do local minors suffice?&Proposition~\go{bound} integrates their entropy over the torus.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

L\"uck \cite[Problem 3.3]{b51-luck} asks for a determinant gap over integral group rings. Ben Aribi \cite[Theorem 2.3 and Corollary 2.5]{b51-ba} computed $\D(1+x+y)=c$ in the free group, giving an upper bound on its Lehmer constants. Here this value is a lower bound in the first class and a threshold for reduction to the classical problem in the second. Theorem~\ref{p51:height} gives finiteness at fixed order for general affine pencils. In this paper order can grow. We shall allow the local choice of a minor to depend on the torus variable.
\section{Two integer polynomials}\label{p48:sec2}
\begin{maintheorem}\label{p48:pair}
For nonzero $P,Q\in R$ put
\[
         J(P,Q)=\max_{0\le s\le1}\exp\int_{\U^a}
                     \log\big((1-s)|P|^2+s|Q|^2\big).
\]
Unless $Q/P$ is a signed Laurent monomial, $J(P,Q)\ge4/3$. Equality occurs for $P=1$, $Q=1-z$.
\end{maintheorem}
\begin{proof}\pf{pair}
The constant case follows from integrality. In one variable, remove initial monomials and signs. If either constant coefficient now exceeds one, its Mahler measure is at least two by Jensen's formula. We may take both constant terms equal to one. Write $Q/P=1+\sum_{j\ge1}a_j z^j$ as a formal series with integer coefficients. Let $n$ be the first index with $a_n\ne0$.

For $0<s<1$ factor $(1-s)|P|^2+s|Q|^2=|h|^2$ on the circle with $h$ a polynomial having no zeros in the open disk and $h(0)>0$. This is the scalar Fej\'er--Riesz factorization. The geometric mean in the theorem is $h(0)^2$. Put $g=h(0)P/h$ and $f=h(0)Q/h$. At a boundary zero divisibility follows from the sum of squares, so both functions are in $H^2$. Thus
\begin{equation}\label{p48:parseval}
       h(0)^2=\sum_{j\ge0}\big((1-s)|g_j|^2+s|f_j|^2\big),
       \qquad g_0=f_0=1,\quad f=(Q/P)g .
\end{equation}
Only the Taylor coefficients at zero enter the last identity. No condition on the other zeros of $P$ is needed.

Use $s=2/3$. At $n$ the least cost of the two coefficients is $2|a_n|^2/9$. Hence we need only consider $a_n=\pm1$. Rotate the variable to make $a_n=-1$. Subsequent coefficients have integral moduli, and those at multiples of $n$ are real integers. If $k>n$ is the first further nonzero index, put $d=a_k$. When $k=2n$ we can suppose $d\le0$ by exchanging $P,Q$ and rotating anew, since the replacement is $1-d$. If this removes that coefficient take the next nonzero one instead. We are free to make the exchange since $J$ optimizes both weights.

The indices divisible by $n$ form a chain. Before $k$, with $v_j=g_{jn}$, its cost through $j=l$ is
\begin{equation}\label{p48:chain}
 1+\sum_{j=1}^l\left(\tfrac13|v_j|^2+\tfrac23|v_j-v_{j-1}|^2\right)
 =\tfrac43+\tfrac43\sum_{j=1}^l|v_j-v_{j-1}/2|^2-\tfrac13|v_l|^2 .
\end{equation}
If $k$ does not exist, let $l$ tend to infinity. Equality holds for the geometric sequence $v_j=2^{-j}$. For $Q=1-z$, $P=1$, the mean at $s$ is $(1+s+\sqrt{1+2s-3s^2})/2$, whose maximum is $4/3$.

If $n$ does not divide $k$, retain the cost at $0,n$ and also the contribution $|g_{k-n}|^2/3$ and the minimum $2|d-g_{k-n}|^2/9$ at $k$. These last two have sum at least $2|d|^2/15$. Hence the total exceeds $4/3$.

Finally let $k=(l+1)n$. Cauchy--Schwarz in the geometric recursion gives
\[
         \tfrac43\sum_{j=1}^l|v_j-v_{j-1}/2|^2
                   \ge |v_l-2^{-l}|^2 .
\]
Adding the minimum at $k$ to \eqref{p48:chain} bounds the excess over $4/3$ below by
\[
   \min_{v\in\C}\left(|v-b|^2-\tfrac13|v|^2+\tfrac29|d-v|^2\right)
                   =d^2/6-bd/2-b^2/8,\qquad b=2^{-l}.
\]
This is positive for $l\ge2$ and every nonzero integer $d$, and for $l=1$ by the choice $d<0$.

For several variables substitute $(z,z^N,\ldots,z^{N^{a-1}})$. The map on exponents eventually separates all differences in the two finite supports. Thus the specialized polynomials cannot become signed translates unless the originals were. The image Haar measures tend weakly to Haar measure on the torus by the character test. Pass to a subsequence on which the maximizing weights converge. Truncating the logarithm below gives continuous upper bounds, and then decreasing the truncation proves the assertion. The maxima exist by the same upper semicontinuity.
\end{proof}

\section{An entropy bound with a commutative coefficient ring}\label{p48:sec3}

For a square matrix $B$ over $R$ of size $m+d$, distinguish its last $d$ diagonal positions. Write $B_{\hat I,\hat J}$ for deletion of distinguished rows $I$ and columns $J$, and let
\[
                 L=B+\operatorname{diag}(0_m,u_1,\ldots,u_d).
\]
For almost every $z\in\U^a$ choose measurably a probability $\pi_z$ on pairs $(I,J)$ with $|I|=|J|$ and $\det B_{\hat I,\hat J}\ne0$ as a polynomial. Put $H(\pi)=-\sum \pi\log\pi$, and $h(p)=H(p,1-p)$.
\begin{proposition}\label{p48:bound}
Suppose for each $i$ that the mean inclusion probabilities in $I$ and $J$ are equal to the same $p_i$, where the mean includes integration over $z$. Then
\begin{equation}\label{p48:entropy}
  2\log\D(L)\ge
    \int\left[H(\pi_z)+\sum_{I,J}\pi_z(I,J)
               \log|\det B_{\hat I,\hat J}(z)|^2\right]\,dz-\sum_i h(p_i).
\end{equation}
\end{proposition}
\begin{proof}\pf{bound}
Approximate $\Z^a$ by its regular action modulo $n$, of size $N=n^a$, and the free letters by independent permutations on these sites. For $a=0$ use $N=n$ trivial sites. There is a deterministic sequence for which every nonidentity reduced group word fixes a vanishing fraction. For a fixed word expose the permutation edges along the path, combining consecutive translations. A nonzero translation in range fixes no site. Between fresh random choices there are boundedly many translations, and the probability of an unintended collision is $O(1/N)$ since the word is reduced in the free product. For words entirely in the abelian factor the assertion is immediate. Use a diagonal choice. Arbitrary phases on the free arrows preserve convergence in moments, uniformly, since they do not change the fixed sites.

Let $B_N$ be the base substitution, and $L_N$ the full substitution with independent uniform phases. Put a separate variable on every distinguished row and column at every site, with the remaining diagonal entries zero, in diagonal matrices $X,Y$. For $t>0$ consider
\[
         B_t(X,Y)=\det\begin{pmatrix}tI+X&iB_N\\iB_N^*&tI+Y\end{pmatrix}.
\]
Its coefficients are nonnegative by expansion in the diagonal variables and complementary minors. At $t=0$ the coefficient at $(I,J)$, now sets of individual slots, is the squared absolute value of the complementary minor. Replace the distinguished $y$ variables by reciprocals and multiply by their product to give a multiaffine stable polynomial. Indeed negate the lower block row. The off-diagonal blocks become adjoints, and the imaginary part is strictly positive in the distinguished coordinates for inputs in the upper half-plane. A vector in the kernel would vanish on these coordinates. On the remaining coordinates the diagonal blocks $tI,-tI$ with adjoint off-diagonal blocks give an invertible matrix by elimination. This proves stability.

Identify the two variables on each arrow and extract degree one in each resulting variable. The answer is
\[
                         \E\det(t^2I+L_N^*L_N).
\]
To see this expand the latter in squared minors, retaining the powers of $t$ from the omitted rows and columns. In each minor different sets of arrows have orthogonal phase monomials. Selecting an arrow deletes its two endpoints from the base minor. The reciprocal on the column side enforces exactly this agreement. This also proves the identity at zero.

We apply the coefficient method of \cite{b48-gur}. For nonnegative coefficients the capacity at exponents $\alpha$ is $\inf_{x>0} f(x)x^{-\alpha}$. Extracting degree one for a pair with exponents $p,1-p$ costs at most a factor $e^{h(p)}$ in capacity. Indeed at fixed remaining variables a slice $a+bx+cy+exy$ has $ae\le bc$ by the upper half-plane test. Optimizing a common scale gives
\[
 \inf_{x,y>0}\frac{a+bx+cy+exy}{x^py^{1-p}}
 \le\inf_{x,y>0}\frac{(\sqrt{bx}+\sqrt{cy})^2}{x^py^{1-p}}
 = e^{2h(p)}b^pc^{1-p}\le e^{h(p)}(b+c).
\]
Use limits at endpoints and zero coefficients. Stability persists by identification, differentiation and real specialization, allowing the zero polynomial. Iterate, assigning $p_i,1-p_i$ to every paired slot of colour $i$.

In computing the initial capacity, average the logarithms of the variables over simultaneous translations of the base. Convexity of log sum exp and invariance of the exponents allow us to use constant variables $x_i,y_i$ on each colour. For the trivial base use all site permutations. Undo the reciprocal substitution. Fourier transformation on the finite abelian group shows that the log capacity divided by $N$ is
\[
 \inf_{x,y>0}
 \left[\frac1N\sum_z\log B_{t,z}(x,y)-\sum_i p_i\log(x_i y_i)\right],
\]
where $B_{t,z}$ uses $B(z)$ and the sum is over the character grid, with repetition for the trivial base. For fixed $t>0$ all coefficients of the multiaffine polynomial $B_{t,z}$ in the distinguished slots are continuous and bounded away from zero, by the all-diagonal contribution. Thus the grid averages converge to the integral uniformly after subtraction of $\sum_i\log((1+x_i)(1+y_i))$. Indeed the normalized polynomial extends positively to the compact cube in the coordinates $x/(1+x),y/(1+y)$.

Discard the positive powers of $t$ after passage to the integral. Weighted arithmetic and geometric means with weights $\pi_z$ give the right side of \eqref{p48:entropy} before the entropy cost, since the marginal terms cancel. The logarithms of nonzero Laurent polynomials are integrable, by Jensen's formula and induction on variables. Finally uniform moment convergence bounds the upper limit of the normalized log of the extracted coefficient by $(\Tr\otimes\tau)\log(t^2I+L^*L)$. Decrease $t$ to zero.
\end{proof}
\section{Two finite tests for branching}\label{p48:sec4}
For a square matrix $K$ over a field let $\mathcal B(K)$ be the maximum of
\[
                        H(\pi)-\sum_i h(p_i)
\]
over probabilities on the pairs $(I,J)$ indexing nonzero square minors $K_{I,J}$, including the empty minor, with $\Pr(i\in I)=\Pr(i\in J)=p_i$. Replacing both sets by complements preserves the expression. Draw the arrow $i\to j$ when $K_{ij}\ne0$.

\begin{lemma}\label{p48:branch}
If some strongly connected component is neither an isolated vertex without a loop nor a single directed cycle, then $\mathcal B(K)\ge\log(4/3)$.
\end{lemma}
\begin{proof}\pf{branch}
We may restrict to a principal submatrix by omitting the other indices. We may also take the Schur complement of a nonzero diagonal entry by including that index in both sets. These operations do not increase $\mathcal B$.

A third operation contracts $i\to j$ for $i\ne j$ when row $i$ and column $j$ each contain just this one entry. Remove that row and column and pair the remaining row $j$ with the remaining column $i$. For any admissible law on the smaller matrix, let $p$ be the common marginal of this pair. Independently add row $i$ and column $j$ together with probability $p$. The enlarged minors are nonzero by expansion, and the additional entropy $h(p)$ cancels the increase of the marginal sum. Contraction preserves strong connectivity and preserves the excess of the number of edges over the number of vertices.

Put $q=2/3$. For two vertices joined both ways and having at least one loop, suppose first that both loops occur. Take the empty minor with probability $1-q$ and otherwise a uniformly chosen entry. The value is
\[
                h(q)+2q\log2-2h(q/2)=\log(4/3).
\]
If only one loop occurs, the full determinant is nonzero. Give the loop probability $1/3$ and the empty minor, full minor and two off-diagonal entries probability $1/6$ each. The entropy is unchanged and the marginals are $1/3$ and $2/3$. On three loopless vertices with two intersecting two-cycles, make independent choices in the two directions between their centre and the two leaves. In each direction use no edge with probability $1-q$, otherwise choose a leaf uniformly. Two chosen entries give a nonzero minor because the central diagonal entry vanishes. The value is $2h(q)+2q\log2-h(q)-2h(q/2)$, as required. These tests allow extra entries as stated, without assuming that an arbitrary sum of matching terms is nonzero.

Take a smallest counterexample. It is strongly connected and every proper induced strongly connected subgraph is a cycle or a singleton. No edge can be contracted. If it has a loop at $v$, every simple cycle of length at least two through $v$ visits every vertex. Fix such a cycle, numbered from $v$. Every further nonloop edge must go backwards among the remaining vertices. A forward shortcut or an extra edge incident to $v$ would shorten the cycle through $v$. Each backward edge defines an interval cycle on the remaining path. These intervals, including singletons for other loops, are disjoint since intersecting ones would give proper branching. On an interval of length at least two vertices the first forward edge can be contracted. Hence we have only the long cycle and loops. If $v$ is the only loop, contract an edge away from $v$. If another loop occurs, take the Schur complement at $v$. For order at least three this joins the predecessor to the successor at a previously zero entry and keeps the other loop. The smaller matrix still branches, a contradiction.

In the loopless case choose a shortest cycle $C$ of length $g$. It has no chords and is proper. A shortest excursion leaving $C$ and returning to it uses all remaining vertices, since the union is strongly connected and branches. Write its outside path as $v_1,\ldots,v_k$. All edges out of $C$ go to $v_1$, all edges into $C$ come from $v_k$, and the path has no forward shortcut. For $k\ge2$ a backward edge on this path creates a cycle. Every choice $u\to v_1$, $v_k\to w$ with $u,w\in C$ gives a second cycle meeting it, using the segment from $w$ to $u$ on $C$. Hence that segment must contain all of $C$. Thus $w$ is the successor of $u$ for every choice, and any other edge on $C$ can be contracted. Without a backward edge, contract $v_1\to v_2$.

For $k=1$ the segment from $w$ to $u$ has length at least $g-2$. If $g\ge3$ this means $u$ is one of the two predecessors of $w$. Either the possible $u$ or the possible $w$ form a singleton, since distinct two-predecessor sets intersect in at most one vertex. The possible $u$ together with the immediate predecessors of possible $w$ occupy at most two vertices. Any edge of $C$ starting elsewhere can be contracted. For $g=2$ either we have the three-vertex test, or the outside vertex has just one entrance and exit at distinct vertices of $C$. In the latter case the opposite edge of $C$ can be contracted.
\end{proof}

\section{Reading the cyclic components}\label{p48:sec5}
\begin{proof}[Proof of Theorem~\ref{p48:torus}]\pf{torus}
First suppose the ordinary determinant vanishes identically. Choose a rational scalar specialization of the $x_i$ attaining the maximum rank over the field $K_0=\mathbb Q(\Z^a)$ of rational functions. After constant changes over $K_0$ this base matrix is $\operatorname{diag}(I_r,0)$, $r<m$. Retain the notation $b_i,c_i$ for the transformed vectors. There is no path
\[
 (c_{j_1})_{\rm right}\ne0,\quad
 (c_{j_{k+1}})_{\rm left}(b_{j_k})_{\rm top}\ne0,\quad
 (b_{j_l})_{\rm bottom}\ne0 ,
\]
where left and top refer to the first $r$ coordinates. Indeed expand the lower Schur complement around this specialization in commuting increments. It vanishes identically by maximality. A shortest path has a nonzero outer product times its intermediate scalars as coefficient up to sign. Its indices cannot repeat and their distances from the starting set determine their order, so no permutation of them cancels the coefficient.

Let $V$ be spanned by the top vectors reached from this starting set. All reached bottom vectors vanish. The $c_i$ at unreached indices vanish on $V$ and on the last $m-r$ inputs. Thus the subspace $V\oplus K_0^{m-r}$ maps into $V\oplus0$ even after inserting arbitrary free letters between the columns and rows. The rational changes of coordinates are invertible as affiliated matrices, since nonzero Laurent polynomials vanish on null sets. A matrix factoring through a space of smaller dimension on this subspace cannot be injective. Here one may use the rank of the range projection, unchanged under invertible affiliated changes by polar decomposition.

Now choose $S$ with $P_S\ne0$. Border $A$ with the columns $b_i$ and the rows $-c_i$ for $i\in S$, putting $u_i^{-1}$ on the new diagonal. Leave the other updates in the original corner. Elimination preserves $\D$, and the new constant matrix $A'$ has determinant $P=P_S$ by ordinary expansion. Thus with updated columns and rows, collected in $B,C$, the matrix has the form $A'+B\Pi^{-1}C$ where $\Pi$ is diagonal in a free basis. Put
\[
             K=-C(A')^{-1}B,\qquad B_0=\begin{pmatrix}A'&B\\-C&0\end{pmatrix}.
\]
The distinguished deletions in Proposition~\ref{p48:bound} give, up to signs, $P\det K_{I^c,J^c}$. In particular $P\det K_{I,J}$ is integral Laurent for all minors, and the principal ones give the original coefficients up to relabelling by symmetric difference with $S$. These identities are ordinary commutative Schur elimination. The free evaluation of $B_0+\operatorname{diag}(0,\Pi)$ has determinant $\D(T)$.

The all-deleted choice gives $\D(T)\ge M(P)$ and proves positivity. More generally use any constant law in the definition of $\mathcal B(K)$, taking complements. Every nonzero integral Laurent polynomial has Mahler measure at least one by iterated Jensen. Thus $2\log\D(T)\ge\mathcal B(K)$. If $\D(T)<c$, Lemma~\ref{p48:branch} leaves only cycles and isolated vertices in the diagonal components.

Fix a cycle and one edge of weight $a$. Write $b$ for the product of its other edge weights, with empty product one. Each subset of the cycle edges gives a minor equal up to sign to the product of its weights, since the cycle is induced. Thus
\[
                          P,\quad Pa,\quad Pb,\quad Pba
\]
are nonzero integral Laurent polynomials. Write $\mz(f)=\int\log|f|$ for a nonzero rational function. In the minor law select the fixed edge with probability $p(z)$ and each other edge independently with constant probability $p=\int p(z)\,dz$. The mean marginals agree. Proposition~\ref{p48:bound} gives
\[
 2\log\D(T)\ge 2\mz(P)+2p\mz(b)
             +\int\{h(p(z))+2p(z)\log|a(z)|\}\,dz-h(p).
\]
For $0<s<1$ use $p(z)=s|a|^2/(1-s+s|a|^2)$. Since $-h(p)\ge p\log s+(1-p)\log(1-s)$, the last two terms together are at least $\int\log(1-s+s|a|^2)$. When $\mz(b)\ge0$ discard $2p\mz(b)$. Otherwise bound it below by $2\mz(b)$. We obtain
\[
          \D(T)^2\ge J(Q,Qa),\qquad
          Q=\begin{cases}P&\mz(b)\ge0,\\Pb&\mz(b)<0.\end{cases}
\]
Endpoint weights follow directly or by integrability. Theorem~\ref{p48:pair} forces every cycle weight to be a signed Laurent monomial.

It remains to compute the determinant, since the entropy estimate was one-sided. Eliminate $A'$ from the bordered matrix. This gives the factor $M(P)$ and the residual matrix $\Pi-K$. These eliminations hold in the algebra of affiliated operators with integrable $\log^+$, using multiplicativity \cite[Propositions 2.5 and 2.6]{b51-hs}. Rational Laurent entries belong to that algebra. A shear has determinant one since it is conjugate to its inverse and to its square. Each diagonal component reduces by elimination either to a unitary or to a unitary factor times $1\pm w$ where $w$ is a group word containing each of its free letters once with fixed orientation. Such a word has infinite order by abelianization. Its spectral law is Haar, so $1\pm w$ has determinant one and its inverse has integrable $\log^+$. This also permits elimination of the blocks above the diagonal. Finally all nonzero principal minors of $K$ are signed monomials, since they select unions of cycles. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p48:lehmer}]\pf{lehmer}
Use the basis change after Theorem~\ref{p48:lehmer}. An integer rank-one matrix factors into an integer column and row by taking a primitive column direction. Theorem~\ref{p48:torus} with $a=0$ gives the first assertion, with sharpness by \cite[Theorem 2.3]{b51-ba}. With $a=1$ it gives the inclusion in the second. Conversely any nonzero integer Laurent polynomial has the Mahler measure of an ordinary polynomial with nonzero constant term. Split products $UV$ in that polynomial by Schur complements with corner $1$ and off-diagonal entries $U,-V$. This produces an integral one-letter affine pencil of the same determinant.
\end{proof}

\begin{research}\label{question-2}
For arbitrary order and any number of free generators, is every positive integral pencil determinant below $2/\sqrt3$ a one-variable integer Mahler measure? Already three unrestricted coefficient slots allow two free letters after changing basis.
\end{research}
\par\endgroup

\begingroup
\piece{III}{Rectangular matrices and the two matrix constants}{49}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p49:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p49:#1}, \hyperref[p49:proof:#1]{proof on p.~\pageref*{p49:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\mathcal T}
\newcommand{\proj}{\operatorname{proj}}
\section{How many coordinates can a kernel use?}\label{p49:sec1}
Write $T$ for a rectangular matrix over a group algebra and $\tr=\Tr\otimes\tau$ for ordinary matrix trace times the group trace. Use
\[
 D^+(T)=\exp\int_{(0,\infty)}\log s\, d\nu_{|T|}(s),
 \qquad \nu_{|T|}(E)=\tr(1_E(|T|)).
\]
For square matrices $\D$ includes the mass at zero. In particular $\D(T)=0$ for a singular square matrix, and $D^+(0)=1$. Both determinants of the empty square are one. We use $P_T=\proj\ker T$ and $Q_T=\proj\overline{\operatorname{ran}T}$. A coordinate of a projection is active if its diagonal entry is neither zero nor the identity. All other coordinates split off by the projection identity.

\begin{maintheorem}\label{p49:projfinite}
Fix $H\ge1$. For all rectangular matrices
\[
                T=A_0+\sum_{i=1}^d A_i u_i,\qquad A_i\in M_{m,n}(\Z),
\]
with $u_i$ free generators and $D^+(T)\le H$, only finitely many pairs $(P_T,Q_T)$ occur on the active coordinates, up to row and column permutations and relabelling the generators. There is no bound on $d,m,n$. The same conclusion holds over $\Z\F_d$ with $d$ and the word length bound fixed and both matrix dimensions unrestricted.
\end{maintheorem}

The two bounds on the support in the second assertion play different roles. For example $[1\ u_1^k]$ has determinant $\sqrt2$ after omission of the kernel. The off-diagonal entries of its kernel projection contain $u_1^k$ or its inverse divided by two, up to sign. Hence the finiteness conclusion cannot hold for unrestricted word length.

\begin{maintheorem}\label{p49:coord}
For every integral matrix over any free group, the total number of active coordinates of $P_T,Q_T$ is at most $\lfloor D^+(T)^2\rfloor$. If $D^+(T)<\sqrt2$, deleting zero rows and columns leaves an injective square matrix. For each $k\ge2$ the row of $k$ ones attains the coordinate bound.
\end{maintheorem}

Use $\Lambda(G)$ for the infimum of the values $D^+(T)>1$ over integer group matrices of arbitrary shape, and $\Lambda^w(G)$ for the restriction to injective square matrices. These are the two matrix constants in L\"uck's question \cite[Definition 3.2]{b51-luck}.

\begin{maintheorem}\label{p49:weak}
Suppose $G$ is nontrivial and all matrices over $\Z G$ have integer von Neumann rank and satisfy $D^+(T)\ge1$. Then the conclusions of Theorem~\ref{p49:coord} hold over $\Z G$, and
\[
                              \Lambda(G)=\Lambda^w(G).
\]
In particular this holds for free groups.
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\draw[fill=MidnightBlue!6,draw=MidnightBlue] (0,0) rectangle (3,2.4);
\draw[fill=teal!18,draw=teal] (.4,0) rectangle (.86,2.4);
\draw[fill=teal!18,draw=teal] (2.15,0) rectangle (2.61,2.4);
\draw[fill=BrickRed!12,draw=BrickRed] (3.27,0) rectangle (3.73,2.4);
\node at (1.5,1.25) {$P$};\node at (3.5,1.25) {$b$};
\node at (1.92,-.34) {$x=P^{-1}b,\quad J=\{j:x_j\ne0\}$};
\draw[->,thick] (4.18,1.21)--node[above] {$P_J,\ b$} (5.7,1.21);
\draw (6.07,0) rectangle (9.07,2.4);
\fill[teal!16] (6.08,1.42) rectangle (7.25,2.39);
\draw (7.25,0)--(7.25,2.4) (6.07,1.42)--(9.07,1.42);
\node at (6.66,1.9) {$A$}; \node at (8.16,1.9) {$B$};
\node at (6.66,.74) {$0$}; \node at (8.16,.74) {$C$};
\draw (9.34,0) rectangle (10,2.4);\draw (9.34,1.42)--(10,1.42);
\node at (9.67,1.9) {$d$};\node at (9.67,.74) {$e$};
\node at (8,-.34) {$Cw=e,\qquad w\in\mathbb Q^{r-v}$};
\end{tikzpicture}
\caption{Only the marked columns can be replaced by $b$ in an invertible minor. A subspace witnessing the rank of $[P_J\ b]$ gives a corner $A$ of order at most $|J|$. The other corner may be arbitrarily large. Its determinant pays for the denominator of the rational vector $w$.}\label{p49:fig}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Unbounded dimensions&Theorem~\go{projfinite} uses the compression in Lemma~\go{small}.\\
Sharp coordinate count&Theorem~\go{coord} follows from Theorem~\go{weak}.\\
All maximal minors&Theorem~\go{minors} holds over every finite tracial von Neumann algebra when the rank is integral.\\
Rigidity at the first threshold&Corollary~\go{edge} identifies the two-coordinate graph.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

Theorem~\ref{p51:graphs} bounds the dimensions of the realization. Here we only use its bounded-order invariant estimate for a single bordered entry. The dimensions in the input are eliminated by counting minors and applying the subspace criterion of Fortin and Reutenauer \cite{b49-fr}. The count by itself makes no reference to a degree or to a realization.
\section{A sum over minors}\label{p49:sec2}
Let the entries belong to a finite von Neumann algebra with faithful normal tracial state $\tau$. The rank of a matrix is the trace of its range projection. For an operator $U$ between projections of equal trace use the determinant between the corners, with the restricted trace, without dividing by that trace.

\begin{maintheorem}\label{p49:minors}
For any $m$ by $n$ matrix $T$ and $t>0$,
\begin{equation}\label{p49:ineq}
 \D(tI_n+T^*T)\ \ge\
 \sum_{k=0}^{\min(m,n)}t^{n-k}
        \sum_{|I|=|J|=k}\D(T_{I,J})^2 .
\end{equation}
If the rank $r$ is an integer, then
\begin{equation}\label{p49:max}
                       D^+(T)^2\ge
               \sum_{|I|=|J|=r}\D(T_{I,J})^2.
\end{equation}
\end{maintheorem}
\begin{proof}\pf{minors}
For a positive matrix $A$ and the first coordinate projection $E$,
\[
           \D(A+tE)\ge\D(A)+t\D(A_{\hat1,\hat1}).
\]
Indeed for $A$ positive invertible eliminate the lower right corner. Its determinant multiplies the one-coordinate determinant of $S+t$ for the positive Schur complement $S$. The derivative of this latter determinant is $\D(S+t)\tau((S+t)^{-1})\ge1$ by Jensen's inequality. Use multiplicativity \cite{b51-fk} and take decreasing limits after adding $\epsilon I$ for the semidefinite case.

Iterate on $T^*T$. The coefficient lower bound for a retained column set $J$ is $\D(T_J^*T_J)$, where $T_J$ has $k$ columns. Apply the same iteration to $T_JT_J^*+sI_m$, retain sets of $k$ rows, divide by $s^{m-k}$ and let $s\downarrow0$. The left side tends to $\D(T_J^*T_J)$ by polar decomposition. This proves \eqref{p49:ineq}. Divide by $t^{n-r}$ and decrease $t$ to zero, retaining just the $r$th summand. The removed kernel contributes exactly this power, proving \eqref{p49:max}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p49:weak}]\pf{weak}
Column rank is an integer matroid rank. Indeed adjoining one coordinate adds between zero and one by the dimension formula for projections. The same formula gives submodularity by taking closed spans. Row rank works identically. Choose a column basis and a row basis. Their intersection is an injective square minor since the selected columns span the whole range after closure, and projection to the chosen rows still has rank $r$. Conversely every injective minor of order $r$ selects two bases. By \eqref{p49:max} and the determinant hypothesis the product of the two basis counts is at most $D^+(T)^2$.

For completeness we count active elements in either matroid. A loop is a zero column. A coloop belongs to every basis and is a coordinate on which the kernel projection vanishes. In fact deleting that column lowers the rank by one precisely when the kernel on the remaining coordinates still has its original dimension. Equality of traces for nested projections gives equality. Apply this argument also to $T^*$ and take the complementary projection for the rows.

Fix a basis in each matroid. Join every element outside it to the basis elements it can replace. The nonisolated vertices are precisely the nonloops that are not coloops. In a nontrivial component $C$ let $v_C,e_C,b_C$ count the vertices, edges and bases of the restriction. The fixed basis and the single exchanges give
\[
                    b_C\ge 1+e_C\ge v_C\ge2 .
\]
Each outside element is spanned by its neighbours, by the fundamental circuit. The component ranks therefore sum to the full rank, so the bases can be chosen independently. Taking components from both matroids together gives, for a nonempty list,
\[
 \#\{\text{active coordinates}\}=\sum_C v_C
       \le\prod_C b_C\le D^+(T)^2 .
\]
The middle inequality follows by induction from $u+v\le uv$ for $u,v\ge2$. If the product is one, only zero rows and columns accompany the injective square minor.

For a nontrivial group under the rank hypothesis every nonidentity element has infinite order, by applying the hypothesis to $1-g$. On the resulting infinite cyclic subgroup a scalar polynomial of Mahler measure strictly between one and $\sqrt2$ suffices. For instance $x^3-x-1$ has its only real root in $(1,\sqrt2)$ and its conjugate pair inside the unit circle. The spectral law of the generator is Haar, so $\Lambda^w(G)<\sqrt2$. The entire determinant sets above one and below $\sqrt2$ agree by the preceding paragraph. The exclusion of the trivial group matters. Its weak constant is two, whereas the row of two ones has determinant $\sqrt2$ after omission of the kernel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p49:coord}]\pf{coord}
The free-field realization for free Haar unitaries \cite[Theorem 1.1]{b51-msy} gives integer ranks, including group words by adjoining a generator corner for each inverse. For the determinant bound approximate the free group by finite regular quotients separating growing balls. The squared product of the nonzero singular values of each integer matrix is a positive integer by the characteristic polynomial of its Gram matrix. The spectral laws converge weakly on a common compact interval by moments. The function equal to $\log s$ for $s>0$ and zero at zero is upper semicontinuous and bounded above there. Truncating below and decreasing to this function gives $\log D^+(T)\ge0$ in the limit. The example has one singular value $\sqrt k$ and its kernel projection is the complement of the constant projection.
\end{proof}

\begin{corollary}\label{p49:rect}
For rectangular integral affine pencils in free generators count the constant coefficient as one of the coefficient matrices. If all but one have rank at most one, the least $D^+$ above one over this class is $2/\sqrt3$. If all but two have rank at most one, the $D^+$ values below $2/\sqrt3$ are precisely the one-variable integer Mahler measures of nonzero polynomials in that interval.
\end{corollary}
\begin{proof}\pf{rect}
Since $2/\sqrt3<\sqrt2$, Theorem~\ref{p49:coord} permits deletion of zero rows and columns at and below the first threshold. The operation preserves every coefficient rank and every positive singular value with its trace. Apply Theorem~\ref{p48:lehmer} to the remaining square, with determinant one for the empty case. The realizing examples there are square pencils.
\end{proof}

\begin{corollary}\label{p49:edge}
Under the hypotheses of Theorem~\ref{p49:weak}, if $D^+(T)=\sqrt2$ and some coordinate is active, exactly two are active on one side only. The corresponding projection is the graph projection of a unitary, up to taking its complement.
\end{corollary}
\begin{proof}\pf{edge}
There are exactly two bases on that side. After taking the adjoint if necessary and dropping inactive coordinates that are zero rows or columns, the matrix is $[P\ b]$ with $P$ square injective. Write $P^{-1}b=x$ in affiliated operators. All entries except one vanish since only one column exchange is possible. To justify this directly, the column replacement at $j$ has determinant $\D(P)\D(x_j)$ by elimination. An entry $x_j$ is either zero or injective, because the rank of the replacement is the order minus one plus the rank of $x_j$. Rank is unchanged by invertible affiliated operations, as follows by identifying the image module with the module of its range projection by polar decomposition. Both full minors have determinant one by \eqref{p49:max}, so the surviving entry $v$ has $\D(v)=1$. Multiplicativity \cite[Propositions 2.5 and 2.6]{b51-hs} gives
\[
                   2=\D(I+xx^*)=\D(1+vv^*).
\]
Here the inverses of bounded matrices with positive determinant have integrable $\log^+$, and triangular shears in this algebra have determinant one since each is conjugate to its square and its inverse. Strict convexity of $\log(1+e^s)$ and $\tau\log(vv^*)=0$ give $vv^*=1$. In a finite algebra $v$ is unitary. The kernel on these two coordinates is the graph of $-v$, after a coordinate exchange.
\end{proof}
\section{The cost of a rational complement}\label{p49:sec3}
Let $P$ be an injective square group matrix of order $r$ and $b$ a column. Put $x=P^{-1}b$. A determinant that controls both pieces of this equation is
\[
                 D^+([P\ b])=\D(P)\D(1+x^*x)^{1/2}.
\]
This follows by factoring the row Gram matrix and using polar decomposition for $x$. If $[P\ b]$ is a compression of $T$ of rank $r=\rank T$, this determinant is at most $D^+(T)$. Indeed compressions do not increase the trace dimension of singular values above any positive threshold, by pulling back a subspace on which the norm is at most that threshold. Integrate the logarithm over the first $r$ units of singular dimension.

\begin{lemma}\label{p49:small}
Suppose $P,b$ are integral affine pencils and $D^+([P\ b])\le H$. If at most $s$ coordinates of $x$ are nonzero, each $x_i$ has a representation
\begin{equation}\label{p49:form}
       q x_i=\omega+u A^{-1} h,\qquad 1\le q\le H,
\end{equation}
where $q,\omega$ are integers, $u$ is an integer row and $A,h$ are integral affine pencils with $A$ square of order at most $s$. For a new free letter $y$,
\[
  0<\D(A)\le H,\qquad
  0<\D\begin{pmatrix}A&h\\-yu&1+y\omega\end{pmatrix}
                 \le\sqrt2 H .
\]
\end{lemma}
\begin{proof}\pf{small}
Take the support $J$ of $x$ and replace $s$ by $|J|$. Over the free field $[P_J\ b]$ has rank $s$. There are rational subspaces of dimensions $v+1$ in its domain and $v$ in its codomain such that every coefficient matrix maps the first into the second. This is the shrunk subspace characterization of noncommutative rank \cite{b49-fr,b51-ggow}. Explicitly, for a tall pencil pad by zero columns to a singular square, apply the criterion, and project away the padding. The dimension loss is at least one and at most one by independence of the first $s$ columns. Here $r\ge s+1$ is the tall or square case. If $r=s$ take the entire domain and codomain. For the affine criterion homogenize by an extra letter, which has the same rank by generic matrix evaluation and division on the right by its invertible input. The criterion may be used over $\mathbb Q$, since generic determinant nonvanishing is unchanged by scalar extension.

The first subspace projects onto the last coordinate, since $P_J$ has full column rank. Its intersection with the first $s$ coordinates therefore has dimension $v$. Embed that intersection by $J$ in $\mathbb Q^r$. Choose integral unimodular bases adapted to this $v$-space and to its target $v$-space, using the saturated lattices in them. Denote the input basis matrix by $U$. In these bases write
\[
              P'=\begin{pmatrix}A&B\\0&C\end{pmatrix},
               \qquad b'=\binom{d}{e}.
\]
Both square diagonal blocks are injective. A vector of the first subspace with last coordinate one gives, after subtracting the first $v$ coordinates, a vector with complement coordinates $-w$ satisfying $e=Cw$ for a rational column $w$.

Let $q$ be the least positive integer with $qw$ integral. The lattice $\Z^{r-v}+\Z w$ contains the standard lattice with index $q$. Each coefficient of $C$ maps the larger lattice into the standard one, because $e=Cw$ has integral coefficients. A basis matrix $V$ of that lattice has $|\det V|=1/q$. Thus $CV$ is integral and injective. The free-group determinant bound gives
\begin{equation}\label{p49:den}
                           q\le\D(C),\qquad q\D(A)\le\D(P).
\end{equation}
Take $q=1$ when the complement is empty. In original coordinates
\[
                   qx=U\binom{A^{-1}(qd-Bqw)}{qw}.
\]
This is \eqref{p49:form}. Elimination in the bordered pencil gives $\D(A)\D(1+yqx_i)$. It is full, since setting $y=0$ makes it full. In the order of positive forms,
\[
 (1+yqx_i)^*(1+yqx_i)\le 2q^2(1+x^*x).
\]
Monotonicity of singular numbers and \eqref{p49:den} give the bound. The bordered argument, including substitution at zero, can also be read over the free field, where fullness of the specialization implies generic fullness by a finite invertible matrix test.
\end{proof}

\section{Finitely many functions on the active coordinates}\label{p49:sec4}

\begin{lemma}\label{p49:entries}
Under the assumptions of Lemma~\ref{p49:small} the functions $x_i$ belong to a finite set of free rational functions up to relabelling generators, depending only on $s,H$. Each uses a bounded number of generators.
\end{lemma}
\begin{proof}\pf{entries}
We recall the invariant estimate of Lemma~\ref{p51:enumerate}. For any integral affine pencil $L=\sum_{j=0}^d L_j u_j$, $u_0=1$, of bounded order $a$ with positive determinant bounded above by $K$, record the coefficients of
\begin{equation}\label{p49:inv}
                     \det\left(\sum_{j=0}^d L_j\otimes Z_j\right),
              \qquad 1\le l\le a^5 ,
\end{equation}
in independent scalar entries of matrices of order $l$. The coefficients are integers. They determine all such determinants in arbitrary orders, by the generating degree bound and determinantal description of matrix semi-invariants \cite[Theorems 1.4 and 1.11]{b51-dm}.

The capacity inequality of Theorem~\ref{p51:capacity} gives
\[
  \inf_{\det S=\det R=1}\sum_j\|S L_j R\|_{\rm HS}^2
   =a\left(\inf_{Y>0}\frac{\det\sum L_j Y L_j^*}{\det Y}\right)^{1/a}
   \le ae K^{2/a}.
\]
For the equality first minimize over $S$ by the arithmetic and geometric mean inequality and put $Y=RR^*$. The coefficients of \eqref{p49:inv} do not change under these scalings. Choose a representative with squared norm at most $aeK^{2/a}+1$. Each coefficient of degree $p=al$ is a sum of at most $(p!)^2$ products of $p$ entries, by choosing a determinant permutation and assigning the specified variables. Hence their moduli are bounded. If an index occurs in a monomial, each product in its coefficient uses an entry of the corresponding matrix. A sufficiently small matrix in Hilbert--Schmidt norm therefore contributes only zero integer coefficients. The squared norm bound leaves only boundedly many other matrices. These observations give a finite collection of lists up to relabelling and zero slots.

Apply the estimate jointly to $A$ and the bordered matrix in Lemma~\ref{p49:small}, keeping the auxiliary index $y$ distinguished. After setting the constant input to the identity, divide the bordered determinant by $\det A(Z)$ at an invertible evaluation. Substitute $y=tW$ for arbitrary $W$. The derivative at zero of the ratio is
\[
                                q\Tr(W x_i(Z)).
\]
Thus the lists and $q$ recover every entry at all common generic evaluations. These evaluations separate the functions. Indeed a nonzero difference represented by \eqref{p49:form} has an invertible block linearization with the two denominators on the diagonal of the auxiliary corner. This linearization and both denominators are simultaneously invertible at some matrix input, by the finite determinant criterion \cite[Theorem 1.4]{b51-ggow}, direct sums and intersection of nonempty open sets. This contradicts equality of the derivatives for every $W$. Deleting unused slots from the original coefficient matrices preserves the two lists by the monomial description, and keeps $A$ full. This proves the final assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p49:projfinite}]\pf{projfinite}
The zero matrix is immediate. Otherwise choose independent rows and columns in $T$, moving their intersection $P$ to the upper left. Over the free field
\[
             T=\binom{I}{Y}P\begin{pmatrix}I&X\end{pmatrix}.
\]
Thus the kernel and closed range are the graphs of $-X$ and $Y$ in the respective coordinate orders. One may verify this also on affiliated modules, since the graph of $Y$ is the range of the isometry $\binom{I}{Y}(I+Y^*Y)^{-1/2}$. Each nonzero coordinate in a column of $X$ gives a distinct basis exchange. By Theorem~\ref{p49:minors} there are at most $\lfloor H^2\rfloor-1$ such exchanges in the whole column matroid. Every column solves an equation of Lemma~\ref{p49:small}. Apply Lemma~\ref{p49:entries} also to the transpose with involution for $Y^*$, using the inverse generators as the free basis. There are only finitely many ways to identify labels across a bounded number of bounded alphabets. This proves the affine assertion.

For fixed alphabet and word length, use separate auxiliary coordinates for each original column of $[P\ b]$. On an input $v$ in that column introduce the outputs $wv$ for all nonempty reduced words $w$ through the length bound. If $w=u_j w'$ impose $v_w-u_jv_{w'}=0$. If $w=u_j^{-1}w'$ impose $u_jv_w-v_{w'}=0$. Use $v_\varnothing=v$. All equations are integral affine, with a triangular auxiliary corner of unitary diagonal. Denote the number of auxiliary coordinates per column by $l$.

Regard the input of the last column as the right side parameter in $Px=b$. Include the auxiliary coordinates for this parameter among the unknowns. The resulting equation $\widetilde P\widetilde x=\widetilde b$ has $\D(\widetilde P)=\D(P)$ by elimination, and its solution consists of $x$, words times its entries and words times $1$, up to signs. Thus
\[
   1+\widetilde x^*\widetilde x=(l+1)(1+x^*x),\qquad
   D^+([\widetilde P\ \widetilde b])\le\sqrt{l+1}\,H .
\]
It has at most $(l+1)s+l$ nonzero solution coordinates when $x$ has at most $s$. Apply Lemma~\ref{p49:entries} and repeat for the adjoint. With fixed alphabet the relabellings are finite as well.
\end{proof}

\begin{research}\label{question-3}
Does a single $\epsilon>0$ give $D^+(T)\ge1+\epsilon$ for every rectangular integral free-group matrix with $D^+(T)>1$? Below $\sqrt2$ one can remove all zero coordinates and work with injective square matrices. In one generator this already includes the classical Lehmer problem.
\end{research}
\begin{research}\label{question-4}
Does the infimum above one over injective square integer group matrices equal the corresponding scalar infimum for every nonabelian free group?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}